\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Packing constants and Minkowski measurability on the line}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Packing constants and Minkowski measurability]{Packing constants and Minkowski measurability on the line}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
For a compact set $A$ on the line let $N(A,\varepsilon)$ be the largest number of points of $A$ with mutual distances
at least $\varepsilon$. If $A$ has Minkowski dimension $d$ and $N(A,\varepsilon)\varepsilon^d$ has a positive and finite
limit for $\varepsilon\to0$, this limit is called the packing constant of $A$. Anderson and Damelin conjectured that it
exists if and only if $A$ is Minkowski measurable. We show that both implications are false for every $d\in(0,1)$. For
$d=1/3$ there are two simple examples, Cantor sets that are built with the same binary tree. If the intervals of the
construction have the lengths $1/j^3$, $j=1,2,3,\dots$, then $N(A,\varepsilon)=1+\lfloor\varepsilon^{-1/3}\rfloor$ for all
$\varepsilon\le1$, but $A$ is not Minkowski measurable. If the gaps have the lengths $1/j^3$, then $A$ is Minkowski
measurable, but $N(A,\varepsilon)\varepsilon^{1/3}$ oscillates between $\zeta(3)^{1/3}$ and $2(\zeta(3)-1)^{1/3}$. For sets
whose gaps are ordered by length one implication was known. The other one holds for all $d\le1/10$ and for all $d$ outside
a countable set, given by the zeros of $\sum_{n\ge1}n^{z-1}/(n+1)$, but not for all $d$. We also prove a second
conjecture of the two authors: the largest number of sets with sum at least $\varepsilon$ into which the lengths of the gaps
can be divided is asymptotic to a multiple of $\varepsilon^{-d}$ if and only if the gaps are those of a Minkowski measurable
set.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Packing functions and neighborhoods}

Let $A$ be an infinite compact subset of the line $\RR$. For $0<\eps\le\max A-\min A$ let $N(A,\eps)$ be the largest
number of points of $A$ with mutual distances at least $\eps$. This is the \emph{packing function} of $A$. If for some
$d>0$ the product $N(A,\eps)\,\eps^d$ has a positive and finite limit for $\eps\to0$, this limit is called the
\emph{packing constant} of $A$.

For $r>0$ let $B_r(A)$ be the set of all real numbers at
distance at most $r$ from $A$, and let $m$ be the Lebesgue measure. The lower and the upper \emph{Minkowski content} of
$A$ in dimension $d$ are the lower and the upper limit of $r^{d-1}m(B_r(A))$ for $r\to0$. As in \cite{AD}, we say that
$A$ has \emph{Minkowski dimension} $d$ if both contents are positive and finite, and that $A$ is \emph{Minkowski
measurable} if, in addition, they are equal.

\begin{conjecture}[Anderson and Damelin {\cite[Conjecture 49]{AD}}]\label{conj:main}
Let $d\in(0,1]$, and let $A\subset\RR$ be an infinite compact set of Minkowski dimension $d$. Then the following are
equivalent:
\begin{enumerate}
\item $A$ is Minkowski measurable.
\item $A$ has a packing constant, that is, $N(A,\eps)\,\eps^d$ has a positive and finite limit for $\eps\to0$.
\end{enumerate}
\end{conjecture}

For $d=1$ both statements are true for every set of Minkowski dimension $1$, that is, for every compact set with
$m(A)>0$. The Minkowski content of such a set is $m(A)$, and $N(A,\eps)\,\eps\to m(A)$ by a theorem of Borodachov, Hardin
and Saff, see \cite[Theorem 15]{AD}. From now on let $0<d<1$.

\subsection{What was known}

A compact set $A$ of Minkowski dimension $d<1$ has measure $0$. The bounded components of $\RR\setminus A$ are called the
\emph{gaps} of $A$. There are infinitely many, and we write $l_1\ge l_2\ge l_3\ge\cdots$ for their lengths. Lapidus and
Pomerance \cite{LP} proved that $A$ is Minkowski measurable if and only if the numbers $l_jj^{1/d}$ converge to a positive
number. Other proofs are due to Falconer \cite{Fa} and to Rataj and Winter \cite{RW}. So statement (1) does not depend on the
order of the gaps on the line. The packing function does.

A compact set of measure $0$ is called \emph{monotone} if the lengths of its gaps do not increase from left to right.
Anderson and Damelin \cite[Theorem 3]{AD} proved that every monotone set with $l_jj^{1/d}\to L>0$ satisfies
\begin{equation}\label{eq:Ad}
  N(A,\eps)\,\eps^d\to A_dL^d,\qquad
  A_d=\sum_{k=1}^\infty\frac{k^d-(k-1)^d}k=\sum_{k=1}^\infty\frac{k^{d-1}}{k+1}.
\end{equation}
So (1) implies (2) for monotone sets. Whether (2) implies (1) for them was left open. For self-similar subsets of the line whose
parts are disjoint, the two statements are equivalent. This follows from work of Lalley \cite{La}, Gatzouras \cite{Ga},
Anderson and Reznikov \cite{AR}, and Kombrink and Winter \cite{KW}, see \cite[Section 1.3]{AD}.

Statement (2) has an older name. A set $A$ with the box-counting dimension $d$ is called \emph{box-counting measurable} if
$N_B(A,x)\,x^{-d}$ has a positive and finite limit for $x\to\infty$, where $N_B(A,x)$ is the largest number of disjoint
closed balls with centers in $A$ and radius $1/x$ \cite[Definition 2.7]{DGMRK}. This is the largest number of points of $A$ with
mutual distances greater than $2/x$, so the two notions are the same. The function $N_B$ was used in this way by Lapidus, Rock
and \v{Z}ubrini\'c \cite{LRZ}. Dettmers, Giza, Morales, Rock and Knox \cite{DGMRK} treat box-counting measurability as an analogue
of Minkowski measurability and show both for nonlattice self-similar sets. They do not ask whether the two are equivalent in
general. In these words, Theorem~\ref{thm:all} below says that for $0<d<1$ neither of them implies the other.

\subsection{Results}

Conjecture~\ref{conj:main} is false for all $d<1$, in both directions. The simplest examples have dimension $1/3$.

\begin{theorem}\label{thm:third}
There are compact sets $A,A'\subset\RR$ of Minkowski dimension $1/3$ with the following properties.
\begin{enumerate}
\item[(a)] $N(A,\eps)=1+\lfloor\eps^{-1/3}\rfloor$ for all $0<\eps\le1$. So $A$ has the packing constant $1$. But $A$ is
not Minkowski measurable.
\item[(b)] The gaps of $A'$ have the lengths $1,\frac18,\frac1{27},\dots,\frac1{j^3},\dots$, so $A'$ is Minkowski
measurable. But $A'$ has no packing constant. The lower and the upper limit of $N(A',\eps)\,\eps^{1/3}$ for $\eps\to0$ are
$\zeta(3)^{1/3}=1.0632\dots$ and $2\,(\zeta(3)-1)^{1/3}=1.1736\dots$.
\end{enumerate}
\end{theorem}

Cantor sets like $A'$ are known as $p$-Cantor sets, here with $p=3$. Cabrelli, Molter, Paulauskas and Shonkwiler \cite{CMPS} removed
gaps of the lengths $1/j^p$ level by level along the binary tree, in each level from left to right, and found the Hausdorff
dimension $1/p$ and bounds for the Hausdorff measure. Our set $A'$ has another order of the gaps within the levels.

\begin{theorem}\label{thm:all}
For every $d\in(0,1)$ there are compact sets $E,E'\subset\RR$ of Minkowski dimension $d$ such that $E$ is Minkowski
measurable and has no packing constant, and $E'$ has a packing constant and is not Minkowski measurable.
\end{theorem}

\begin{theorem}\label{thm:monotone}
For complex $z$ with $\re z<1$ let $f(z)=\sum_{n\ge1}n^{z-1}/(n+1)$, and let $D$ be the set of all numbers $d\in(0,1)$ such
that $f$ has a zero with real part $d$.
\begin{enumerate}
\item[(a)] If $d\in(0,1)$ is not in $D$, then a monotone set of Minkowski dimension $d$ has a packing constant if and
only if it is Minkowski measurable.
\item[(b)] If $d\in D$, then there is a monotone set of Minkowski dimension $d$ that has a packing constant and is not
Minkowski measurable.
\item[(c)] The set $D$ is countable and not empty, and it contains no number $d\le\frac1{10}$.
\end{enumerate}
\end{theorem}

This is an analogue of a theorem of Lapidus and Maier \cite{LM} on the spectrum of fractal strings, in which the zeta
function takes the place of $f$, see Remark~\ref{rem:LM}.

Anderson and Damelin also consider the following problem, in which there is no geometry left. Let $\Lambda$ be a sequence
$l_1\ge l_2\ge\cdots$ of positive numbers with a finite sum. For $\eps>0$ let $N(\Lambda,\eps)$ be the largest number $N$
such that the indices $1,2,3,\dots$ can be divided into $N$ disjoint sets with $\sum l_j\ge\eps$ over each of them.

\begin{conjecture}[Anderson and Damelin {\cite[Conjecture 50]{AD}}]\label{conj:partition}
Let $d\in(0,1)$, and suppose that the numbers $l_jj^{1/d}$ stay between two positive constants. Then the following are
equivalent:
\begin{enumerate}
\item $l_jj^{1/d}$ converges to a positive number.
\item $N(\Lambda,\eps)\,\eps^d$ converges to a positive number for $\eps\to0$.
\end{enumerate}
\end{conjecture}

If $l_jj^{1/d}\to L>0$, then the lower and the upper limit of $N(\Lambda,\eps)\,\eps^d$ lie between $A_dL^d$ and
$L^d/(1-d)$ by \cite[Proposition 30]{AD}. The authors suspected that the lower bound is not the best possible one. We
show that the upper bound is the true value, and that the conjecture is true.

\begin{theorem}\label{thm:partition}
Let $0<d<1$, and let $\Lambda$ be any sequence $l_1\ge l_2\ge\cdots$ of positive numbers with a finite sum. Then $l_jj^{1/d}$
converges to a positive number $L$ if and only if $N(\Lambda,\eps)\,\eps^d$ converges to a positive number $c$ for $\eps\to0$. In
this case $c=L^d/(1-d)$. So Conjecture~\textup{\ref{conj:partition}} is true, and its hypothesis on the numbers $l_jj^{1/d}$ is not
needed.
\end{theorem}

So the conjecture on sets is false, and the one on lengths is true, see Remark~\ref{rem:order}.

\subsection{The idea of the two Cantor sets}

A Cantor set arises if we remove an open interval from the middle of an interval, do the same with the two intervals
that are left, and so on. If every removed interval is at least as long as each of the two intervals beside it, then the
packing function only counts intervals: $N(A,\eps)$ is $1$ plus the number of intervals of length at least $\eps$ that
occur in the construction (Lemma~\ref{lem:tree}). The Minkowski contents depend only on the lengths of the removed
intervals, the gaps. So we number the intervals in a suitable way and use the numbers $1/j^3$ twice: as lengths of the
intervals for the set $A$ of Theorem~\ref{thm:third}, and as lengths of the gaps for $A'$. In both cases the other one of the
two sequences turns out to be irregular. See Figure~\ref{fig:sets}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=12.2cm,y=1cm]
\fill[black!55] (0,0) rectangle (1,0.16);
\fill[black!55] (0,-0.65) rectangle (0.125,-0.49);
\fill[black!55] (0.962963,-0.65) rectangle (1,-0.49);
\fill[black!55] (0,-1.3) rectangle (0.015625,-1.14);
\fill[black!55] (0.12037,-1.3) rectangle (0.125,-1.14);
\fill[black!55] (0.962963,-1.3) rectangle (0.970963,-1.14);
\fill[black!55] (0.997085,-1.3) rectangle (1,-1.14);
\node[above] at (0.5,0.16) {\small $I_1$, length $1$};
\node[right] at (0.13,-0.57) {\small $I_2$, length $\frac18$};
\node[left] at (0.957,-0.57) {\small $I_3$, length $\frac1{27}$};
\node[below] at (0.006,-1.3) {\small $I_4$};
\node[below] at (0.122,-1.3) {\small $I_6$};
\node[below] at (0.962,-1.3) {\small $I_5$};
\node[below] at (1.002,-1.3) {\small $I_7$};
\begin{scope}[yshift=-2.7cm]
\fill[black!55] (0,0) rectangle (1.202057,0.16);
\fill[black!55] (0,-0.65) rectangle (0.150257,-0.49);
\fill[black!55] (1.150257,-0.65) rectangle (1.202057,-0.49);
\fill[black!55] (0,-1.3) rectangle (0.018782,-1.14);
\fill[black!55] (0.143782,-1.3) rectangle (0.150257,-1.14);
\fill[black!55] (1.150257,-1.3) rectangle (1.16063,-1.14);
\fill[black!55] (1.197667,-1.3) rectangle (1.202057,-1.14);
\node[above] at (0.601,0.16) {\small $I_1$, length $\zeta(3)$};
\node at (0.65,-0.57) {\small gap of length $1$};
\node[below] at (0.0812,-0.94) {\small gap $\frac18$};
\node[below] at (1.1791,-1.3) {\small gap $\frac1{27}$};
\end{scope}
\end{tikzpicture}
\caption{The first three generations of intervals, drawn to scale. Above: the set $A$ of Theorem~\ref{thm:third}, where the
intervals have the lengths $1/j^3$. Below: the set $A'$, where the gaps have the lengths $1/j^3$.}\label{fig:sets}
\end{figure}

The proofs do not use a computer. Section~\ref{sec:programs} describes two programs that check finite parts of the statements,
and Section~\ref{sec:questions} contains some questions.

\section{Gaps and Minkowski contents}\label{sec:gaps}

Let $A$ be an infinite compact set of measure $0$. It has infinitely many gaps, and the sum of their lengths
$l_1\ge l_2\ge\cdots$ is $\max A-\min A$. For $x>0$ let $J(x)$ be the number of gaps of length at least $x$. This number
is finite, and $J(x)\to\infty$ for $x\to0$.

\begin{proposition}[Lapidus and Pomerance \cite{LP}]\label{prop:gaps}
Let $0<d<1$, and let $A$ be as above.
\begin{enumerate}
\item[(a)] $A$ has Minkowski dimension $d$ if and only if $J(x)x^d$ stays between two positive constants for all small
$x$, and also if and only if $l_jj^{1/d}$ stays between two positive constants for all $j$.
\item[(b)] $A$ is Minkowski measurable of dimension $d$ if and only if $J(x)x^d$ converges to a positive number for
$x\to0$, and also if and only if $l_jj^{1/d}$ converges to a positive number $L$. Then $J(x)x^d\to L^d$, and the Minkowski
content of $A$ is $2^{1-d}L^d/(1-d)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Up to a set of measure $0$, the set $B_r(A)$ consists of two intervals of length $r$ outside of $[\min A,\max A]$ and, for
every $j$, of a part of length $\min(l_j,2r)$ of the $j$th gap. With
\begin{equation}\label{eq:U}
  U(y)=\sum_j\min(l_j,y)=\int_0^yJ(x)\,dx
\end{equation}
we get $r^{d-1}m(B_r(A))=2r^d+2^{1-d}(2r)^{d-1}U(2r)$, and $2r^d\to0$. So $A$ has Minkowski dimension $d$ if and only if
$y^{d-1}U(y)$ stays between two positive constants for small $y$, and it is Minkowski measurable if and only if $y^{d-1}U(y)$
converges to a positive number for $y\to0$.

If $a\le J(x)x^d\le b$ for small $x$, then $a/(1-d)\le y^{d-1}U(y)\le b/(1-d)$ for small $y$, and if $J(x)x^d\to c$, then
$y^{d-1}U(y)\to c/(1-d)$. For the converse we use that $J$ does not increase. So for $y>0$ and $\lambda>1$ the difference
$U(\lambda y)-U(y)$ lies between $(\lambda-1)\,y\,J(\lambda y)$ and $(\lambda-1)\,y\,J(y)$. If $0<a\le y^{d-1}U(y)\le b$ for small
$y$, then $J(y)y^d\le y^{d-1}U(y)\le b$ and $J(y)y^d\ge(a\lambda^{1-d}-b)/(\lambda-1)$, which is positive for large $\lambda$. Now let
$y^{d-1}U(y)\to c/(1-d)$. Then the lower and the upper limit of $J(y)y^d$ lie between $q(\lambda)$ and $\lambda^dq(\lambda)$, where
$q(\lambda)=\frac c{1-d}\cdot\frac{\lambda^{1-d}-1}{\lambda-1}$. For $\lambda\to1$ both bounds tend to $c$. So $J(y)y^d\to c$.

Finally, $J(x)<j\le J(l_j)$ for $x>l_j$, and $l_{J(x)+1}<x\le l_{J(x)}$ for $x\le l_1$. So $J(x)x^d$ stays between two positive
constants for small $x$ if and only if $jl_j^d=(l_jj^{1/d})^d$ does so for all $j$, and it converges to $c=L^d$ if and only if
$l_jj^{1/d}\to L$. Then the Minkowski content is $2^{1-d}c/(1-d)$.
\end{proof}

\section{Two Cantor sets of dimension $1/3$}\label{sec:third}

\subsection{The packing function of certain Cantor sets}

Take an infinite binary tree. It has a first node, every node has a left child and a right child, and every node is
reached from the first one in finitely many steps. The nodes that are reached in $k$ steps form generation $k$. Let every
node $j$ have a length $c_j>0$ such that
\begin{equation}\label{eq:G}
  g_j:=c_j-c_a-c_b\;\ge\;\max(c_a,c_b)\qquad\text{if $a$ and $b$ are the children of $j$.}
\end{equation}
Now we construct a closed interval $I_j$ of length $c_j$ for every node $j$. The first interval begins at $0$. If $I_j$ is
constructed, and $a$ is the left child and $b$ the right child of $j$, let $I_a$ and $I_b$ be the intervals of lengths $c_a$
and $c_b$ at the left end and at the right end of $I_j$. So these two are what is left of $I_j$ when an open interval of
length $g_j$ is removed. Let $A$ be the set of all points that lie in an interval of every generation.

\begin{lemma}\label{lem:tree}
The set $A$ is compact and has measure $0$. Its gaps are the removed open intervals, so they have the lengths $g_j$. If
$\eps>0$ is at most the length of the first interval, then
\[
  N(A,\eps)=1+\#\{j:c_j\ge\eps\}.
\]
\end{lemma}

\begin{proof}
Let $a$ and $b$ be the children of $j$. By \eqref{eq:G} we have $c_a+c_b\le2g_j$, and hence $c_a+c_b\le\frac23c_j$. So the
total length of the intervals of generation $k$ tends to $0$ for $k\to\infty$, and $A$, the intersection of the unions of
these intervals, is compact and has measure $0$. The two ends of $I_j$ are also ends of $I_a$ and $I_b$. So they lie in
intervals of all generations and belong to $A$. A point of the first interval that is not in $A$ lies in a removed
interval. So the removed intervals are the gaps of $A$.

By \eqref{eq:G} we also have $c_a,c_b<\frac12c_j$. So the lengths decrease along every path in the tree, and the set $S$ of all
nodes $j$ with $c_j\ge\eps$ is finite. It contains the first node and, with every other node, its parent. Let $S'$ be the set
of all nodes outside of $S$ whose parent is in $S$. The $2|S|$ children of the nodes in $S$ are the nodes in $S'$ and the nodes
in $S$ except the first one. Hence $|S'|=|S|+1$.

Every infinite path from the first node contains exactly one node of $S'$. So the intervals $I_b$ with $b\in S'$ cover $A$.
They are shorter than $\eps$, so points with distances at least $\eps$ lie in different ones, and $N(A,\eps)\le|S'|$.

For $b\in S'$ let $x_b$ be the end of $I_b$ that is also an end of the interval of its parent. We claim that any two of these
points have distance at least $\eps$. Let $j$ be the last common ancestor of two different nodes $b,b'\in S'$. All ancestors
of $b$ and $b'$ are in $S$. So none of the two is an ancestor of the other one, and $j\in S$. If both are children of $j$, then
$x_b$ and $x_{b'}$ are the two ends of $I_j$, and their distance is $c_j\ge\eps$. Otherwise one of them is not a child of $j$, but
lies below a child $i$ of $j$, and then $i\in S$. The points $x_b$ and $x_{b'}$ lie on different sides of the interval that was
removed from $I_j$, so their distance is at least $g_j\ge c_i\ge\eps$. This proves the claim, and $N(A,\eps)\ge|S'|$.
\end{proof}

\subsection{The numbering}

For both sets we use the same tree. Its nodes are the numbers $1,2,3,\dots$, the first node is $1$, and for
$2^k\le j<2^{k+1}$
\begin{equation}\label{eq:children}
  \text{the left child of $j$ is $j+2^k$, and the right child of $j$ is $j+2^{k+1}$.}
\end{equation}
In the binary system the children of $j$ are obtained by writing a new digit, $0$ or $1$, directly after the first digit.
For example, $5=101_2$ has the children $9=1001_2$ and $13=1101_2$. So every number $j\ge2$ is a child of exactly one node,
and generation $k$ consists of the numbers from $2^k$ to $2^{k+1}-1$. We often write $j=2^k(1+t)$ with $0\le t<1$. Then the
children of $j$ are $2^k(2+t)$ and $2^k(3+t)$.

\subsection{A packing constant without measurability}

\begin{proof}[Proof of Theorem~\ref{thm:third}(a)]
Let $c_j=1/j^3$. For $j=2^k(1+t)$ with the children $a=2^k(2+t)$ and $b=2^k(3+t)$ we have $c_a>c_b$ and
\[
  \frac{2c_a+c_b}{c_j}=2\Bigl(\frac{1+t}{2+t}\Bigr)^3+\Bigl(\frac{1+t}{3+t}\Bigr)^3
  <2\Bigl(\frac23\Bigr)^3+\Bigl(\frac12\Bigr)^3=0.717\dots<1,
\]
because the two fractions increase with $t$. So \eqref{eq:G} holds. Let $A$ be the set of Lemma~\ref{lem:tree}. For $0<\eps\le1$ we get
$N(A,\eps)=1+\#\{j:1/j^3\ge\eps\}=1+\lfloor\eps^{-1/3}\rfloor$, and hence the packing constant $1$.

The gaps of $A$ have the lengths $g_j=8^{-k}G(t)$ with $G(t)=(1+t)^{-3}-(2+t)^{-3}-(3+t)^{-3}$. The function $G$ decreases on $[0,1]$,
since
$-\frac13(1+t)^4G'(t)=1-(\frac{1+t}{2+t})^4-(\frac{1+t}{3+t})^4\ge1-(\frac23)^4-(\frac12)^4>0$. Its values at the ends are
$G(0)=\frac{181}{216}$ and $G(1)=\frac{125}{1728}$. Consider a node $j=2^k(1+t)$ with
\begin{equation}\label{eq:window}
  \tfrac18G(0)<G(t)\le8G(1),\qquad\text{where}\quad\tfrac18G(0)=0.1047\dots,\quad8G(1)=0.5787\dots.
\end{equation}
Then the gaps that belong to earlier generations are at least $8^{-(k-1)}G(1)\ge g_j$, and those that belong to later
generations are at most $8^{-(k+1)}G(0)<g_j$. In generation $k$ exactly the gaps of the nodes $2^k,2^k+1,\dots,j$ are at least
$g_j$. So exactly $j$ gaps have a length of at least $g_j$. This means that $g_j$ is the $j$th term $l_j$ of the ordered
sequence of the lengths, and
\begin{equation}\label{eq:lj}
  l_jj^3=g_jj^3=(1+t)^3G(t)=1-\Bigl(\frac{1+t}{2+t}\Bigr)^3-\Bigl(\frac{1+t}{3+t}\Bigr)^3 .
\end{equation}
Condition \eqref{eq:window} holds for $t=\frac14$ and for $t=\frac34$, because $G(\frac14)=0.3950\dots$ and
$G(\frac34)=0.1195\dots$. The nodes with $t=\frac14$ are the numbers $5\cdot2^m$, and those with $t=\frac34$ are the numbers
$7\cdot2^m$, where $m=0,1,2,\dots$. So
\begin{align*}
  l_jj^3&=1-\Bigl(\frac59\Bigr)^3-\Bigl(\frac5{13}\Bigr)^3=0.7716\dots&&\text{for all $j=5\cdot2^m$,}\\
  l_jj^3&=1-\Bigl(\frac7{11}\Bigr)^3-\Bigl(\frac7{15}\Bigr)^3=0.6406\dots&&\text{for all $j=7\cdot2^m$.}
\end{align*}
Hence $l_jj^3$ does not converge. The last two expressions in \eqref{eq:lj} are equal to $g_j/c_j$ for every node $j$, and they lie
between $1-(\frac23)^3-(\frac12)^3>\frac12$ and $1$. So $\frac1{2j^3}\le g_j\le\frac1{j^3}$ for all $j$, and therefore
$\frac12\le l_jj^3\le1$ for all $j$. By Proposition~\ref{prop:gaps} the set $A$ has Minkowski dimension $1/3$ and is not
Minkowski measurable.
\end{proof}

\subsection{Measurability without a packing constant}

\begin{proof}[Proof of Theorem~\ref{thm:third}(b)]
Now we want the gaps to have the lengths $g_j=1/j^3$. Then $c_j$ has to be the sum of $1/n^3$ over all nodes $n$ of the
part of the tree that begins at $j$. If $j=2^k+i$ with $0\le i<2^k$, these nodes are the numbers $q2^k+i$ with
$q=1,2,3,\dots$. Indeed, $q=1$ gives $j$. If $2^p\le q<2^{p+1}$, then $2^{k+p}\le q2^k+i<2^{k+p+1}$, so by \eqref{eq:children}
the children of $q2^k+i$ are $(q+2^p)2^k+i$ and $(q+2^{p+1})2^k+i$, and $q+2^p$ and $q+2^{p+1}$ are the children of $q$. So we
define
\begin{equation}\label{eq:hurwitz}
  c_j=\sum_{q=1}^\infty\frac1{(q2^k+i)^3}=8^{-k}\sum_{q=1}^\infty\frac1{(q+t)^3}\qquad\text{for $j=2^k+i=2^k(1+t)$.}
\end{equation}
Then $c_j=\frac1{j^3}+c_a+c_b$ for the children $a$ and $b$ of $j$, and this means that $g_j=1/j^3$. The left child
$a=2^{k+1}+i$ has the longer interval, and
\[
  j^3c_a=\sum_{q=1}^\infty\Bigl(\frac{1+t}{2q+t}\Bigr)^3\le\sum_{q=1}^\infty\Bigl(\frac2{2q+1}\Bigr)^3=7\zeta(3)-8=0.414\dots<1,
\]
again because the fractions increase with $t$. So \eqref{eq:G} holds. Let $A'$ be the set of Lemma~\ref{lem:tree}. Its gaps
have the lengths $1,\frac18,\frac1{27},\dots$, so $l_jj^3=1$ for all $j$. By Proposition~\ref{prop:gaps} it is Minkowski
measurable of dimension $1/3$.

For $0\le t\le1$ let $h(t)=\sum_{q\ge1}(\frac{1+t}{q+t})^3$. The terms with $q\ge2$ increase with $t$. So $h$ increases from
$h(0)=\zeta(3)$ to $h(1)=8(\zeta(3)-1)$, and \eqref{eq:hurwitz} says that $j^3c_j=h(t)$ for $j=2^k(1+t)$. The lengths decrease:
$c_1>c_2>c_3>\cdots$. Within a generation this is clear from
\eqref{eq:hurwitz}. If $j$ is the last node of generation $k$, then $j+1=2^{k+1}$ and
\begin{equation}\label{eq:jump}
  c_j>8^{-k}\sum_{q=1}^\infty\frac1{(q+1)^3}=8^{-(k+1)}h(1)>8^{-(k+1)}h(0)=c_{j+1}.
\end{equation}
So Lemma~\ref{lem:tree} gives $N(A',\eps)=1+j$ for $c_{j+1}<\eps\le c_j$. For these $\eps$ we have
\[
  h(0)\le(j+1)^3c_{j+1}<N(A',\eps)^3\,\eps\le(j+1)^3c_j\le\Bigl(1+\frac1j\Bigr)^3h(1).
\]
So the lower limit of $N(A',\eps)^3\,\eps$ is at least $h(0)$, and the upper limit is at most $h(1)$. In both cases we have
equality. For $\eps=c_j$ with $j=2^k$ we get $N(A',\eps)^3\,\eps=(1+\frac1j)^3h(0)$. For $\eps=c_j$ with $j=2^{k+1}-1$ we have
$t=1-2^{-k}$ and $N(A',\eps)^3\,\eps=(1+\frac1j)^3h(1-2^{-k})$, which tends to $h(1)$. The third roots of $h(0)$ and $h(1)$ are
the two numbers in the theorem. They are different, so $A'$ has no packing constant.
\end{proof}

The oscillation can be seen in \eqref{eq:jump}. No interval has a length between $8^{-(k+1)}h(0)$ and $8^{-(k+1)}h(1)$. So
$N(A',\eps)$ does not change in this range, while $\eps$ grows by a fixed factor. In decreasing order the same gaps have the packing
constant $A_{1/3}=1.4158\dots$ by \eqref{eq:Ad}.

\section{Every dimension}\label{sec:all}

\subsection{Sets with a given sequence of gaps}

Let $b_1,b_2,\dots$ be positive numbers with a finite sum. The points $0,\,b_1,\,b_1+b_2,\,\dots$ together with their limit
form a compact set of measure $0$ whose gaps have the lengths $b_1,b_2,\dots$, in this order from left to right. We call it
\emph{the set with the gaps} $b_1,b_2,\dots$. Every monotone set with infinitely many gaps has this form with
$b_1\ge b_2\ge\cdots$, up to a translation.

A \emph{run} is a finite or infinite set of consecutive gaps, and its length is the sum of the lengths of its gaps. If points
$x_1<\dots<x_N$ of the set have distances at least $\eps$, then the gaps between $x_i$ and $x_{i+1}$ form a run of length at least
$\eps$ for each $i<N$. Conversely, $n$ disjoint runs of length at least $\eps$ give $n+1$ points with distances at least $\eps$, the
left ends of the runs and the right end of the last one. So $N(A,\eps)-1$ is the largest number of such runs.

\begin{proposition}\label{prop:formula}
Let $A$ be a monotone set of Minkowski dimension $d\in(0,1)$. Then
\begin{equation}\label{eq:formula}
  N(A,\eps)=\sum_{k=1}^\infty\frac{J(\eps/k)}{k(k+1)}+o(\eps^{-d})\qquad(\eps\to0).
\end{equation}
If $J(x)=(\theta(x)+o(1))\,x^{-d}$ with a function $\theta$ such that $\theta(cx)-\theta(x)\to0$ for $x\to0$ and every $c>0$, then
$N(A,\eps)=(A_d\,\theta(\eps)+o(1))\,\eps^{-d}$.
\end{proposition}

For constant $\theta$ this is the theorem of Anderson and Damelin in \eqref{eq:Ad}. Their proof uses linear programming.

\begin{proof}
There is a constant $C$ with $J(x)\le Cx^{-d}$ for all $x>0$. By \eqref{eq:U} the total length of the gaps shorter than $x$ is
\begin{equation}\label{eq:tail}
  \sum_{l_j<x}l_j\le U(x)=\int_0^xJ(y)\,dy\le\frac C{1-d}\,x^{1-d}.
\end{equation}
For $k\ge1$ let class $k$ be the set of all gaps with $\eps/k\le l_j<\eps/(k-1)$, where $\eps/0=\infty$. It consists of
$n_k=J(\eps/k)-J(\eps/(k-1))$ consecutive gaps, where $J(\infty)=0$. Fix $K\ge1$. Any $k$ consecutive gaps of class $k$ form a run
of length at least $\eps$. So $N(A,\eps)\ge\sum_{k\le K}\lfloor n_k/k\rfloor\ge\sum_{k\le K}n_k/k-K$.

On the other hand, take $N(A,\eps)-1$ disjoint runs of length at least $\eps$. A run that begins in class $k$ has at least $k$
gaps, because its first $k-1$ gaps have a total length less than $\eps$. Of the runs that begin in class $k$, all except the
last one consist of gaps of class $k$. So there are at most $n_k/k+1$ of them. The runs that begin with a gap shorter than
$\eps/K$ consist of such gaps. By \eqref{eq:tail} their number is at most $C_1K^{d-1}\eps^{-d}$ with $C_1=C/(1-d)$. Together we get
\[
  \Bigl|N(A,\eps)-\sum_{k=1}^K\frac{n_k}k\Bigr|\le K+1+C_1K^{d-1}\eps^{-d},\qquad
  \sum_{k=1}^K\frac{n_k}k=\sum_{k=1}^{K-1}\frac{J(\eps/k)}{k(k+1)}+\frac{J(\eps/K)}K,
\]
where the second formula is a summation by parts. Its last term, and the sum of $J(\eps/k)/(k(k+1))$ over $k\ge K$, are at most
$C_2K^{d-1}\eps^{-d}$ with a constant $C_2$ that depends only on $C$ and $d$. Now multiply by $\eps^d$, let first $\eps\to0$ and then
$K\to\infty$. This proves \eqref{eq:formula}.

For the second statement note that $\eps^dJ(\eps/k)=k^d(\theta(\eps/k)+o(1))=k^d\,\theta(\eps)+o(1)$ for every fixed $k$, that
$\eps^dJ(\eps/k)\le Ck^d$ for all $k$, and that $\sum_kk^d/(k(k+1))=A_d$ converges.
\end{proof}

\subsection{A riffle}

Let $a_j=j^{-1/d}$, and let $M$ be the set with the gaps $a_1,a_2,a_3,\dots$. This is the standard example of a monotone set
that is Minkowski measurable. We rearrange some of its gaps like two packets of cards in a riffle.

\begin{proposition}\label{prop:riffle}
Let $T_1<T_2<\cdots$ be positive integers with $T_{n+1}>3T_n$ for all $n$ and $T_{n+1}/T_n\to\infty$. Let $E$ be the set with the
gaps $a_1,a_2,a_3,\dots$ in this order, except that for every $n$ the gaps $a_j$ with $T_n<j\le3T_n$ stand in the order
\[
  a_{T_n+1},\ a_{2T_n+1},\ a_{T_n+2},\ a_{2T_n+2},\ \dots,\ a_{2T_n},\ a_{3T_n}.
\]
Then $E$ is Minkowski measurable of dimension $d$. But with $k=\lceil(3/2)^{1/d}\rceil$ we have
\[
  \liminf_{\eps\to0}N(E,\eps)\,\eps^d\le A_d-\frac1{2k}<A_d\le\limsup_{\eps\to0}N(E,\eps)\,\eps^d .
\]
\end{proposition}

For $\eps=a_{2T_n}$ the gaps $a_j$ with $2T_n<j\le3T_n$ are a little shorter than $\eps$. In $M$ they form runs together, but in $E$
they are isolated between gaps that are long enough without them, and so they are wasted.

\begin{proof}
The $j$th longest gap of $E$ has the length $j^{-1/d}$. So $E$ is Minkowski measurable by Proposition~\ref{prop:gaps}. By
\eqref{eq:Ad} we have $N(M,\eps)\,\eps^d\to A_d$. For $T\ge1$ we have
$\sum_{j>T}a_j\le\int_T^\infty x^{-1/d}\,dx=\frac d{1-d}T^{1-1/d}$. If $\eps=a_i$, then this sum is at most
$\frac d{1-d}(\frac iT)^{1/d-1}i\eps$. So if $i/T\to0$, then only $o(i)$ disjoint runs of length at least $\eps$ can consist of gaps
$a_j$ with $j>T$. We use this twice.

Let $T=T_n$, $T'=T_{n+1}$ and $\eps=a_{2T}$, and take $N(E,\eps)-1$ disjoint runs of $E$ of length at least $\eps$. At most $2T$ of
them contain a gap $a_j$ with $j\le2T$. The gaps $a_j$ with $j>2T$ are shorter than $\eps$, and for $2T<j<3T$ they stand between
two gaps with an index of at most $2T$. So the other runs consist of gaps $a_j$ with $j\ge3T$. At most one of them contains
$a_{3T}$, and at most $1+o(T)$ contain a gap $a_j$ with $j>T'$. The remaining ones, say $P$ runs, consist of gaps $a_j$ with
$3T<j\le T'$ and are also runs of $M$. So $N(E,\eps)\le2T+P+o(T)$. In $M$ we have these $P$ runs, the $2T$ runs of
one gap $a_j$ with $j\le2T$, and at least $T/k-1$ disjoint runs of $k$ consecutive gaps $a_j$ with $2T<j\le3T$, whose length is at
least $ka_{3T}=k(2/3)^{1/d}\eps\ge\eps$. So $N(M,\eps)\ge2T+P+T/k-1\ge N(E,\eps)+T/k-o(T)$. Since $\eps^{-d}=2T$, the lower limit of
$N(E,\eps)\,\eps^d$ is at most $A_d-1/(2k)$.

Now let $i$ be the integer part of $(T_nT_{n+1})^{1/2}$ and $\eps=a_i$, and take $N(M,\eps)-1$ disjoint runs of $M$ of length at
least $\eps$. At most $3T_n$ of them contain a gap $a_j$ with $j\le3T_n$, and at most $1+o(i)$ contain a gap $a_j$ with $j>T_{n+1}$.
The other ones are also runs of $E$. So $N(E,\eps)\ge N(M,\eps)-o(i)$, and since $\eps^{-d}=i$, the upper limit of
$N(E,\eps)\,\eps^d$ is at least $A_d$.
\end{proof}

\subsection{Alternating gaps}\label{sec:alternating}

It remains to construct, for every $d\in(0,1)$, a set that has a packing constant and is not Minkowski measurable. We put
two sets side by side and let their sizes vary slowly, so that the changes of the two packing functions cancel, but not the
changes of the numbers of gaps.

For $0<x<1/e$ let $\sigma(x)=\sin(\log\log(1/x))$. For $x\to0$ this function oscillates between $-1$ and $1$, but so slowly
that
\begin{equation}\label{eq:sigma}
  x\,\sigma'(x)\to0\qquad\text{and}\qquad\sigma(cx)-\sigma(x)\to0\quad\text{for every $c>0$.}
\end{equation}
Let $|\rho|\le\frac12$ and $\theta(x)=1+\rho\,\sigma(x)$. By \eqref{eq:sigma} the function $F(x)=\theta(x)\,x^{-d}$ has a negative
derivative on some interval $(0,x_0]$. Let $b_1>b_2>b_3>\cdots$ be the numbers $x$ in this interval for which $F(x)$ is an
integer. Then
\begin{equation}\label{eq:count}
  \#\{i:b_i\ge x\}=F(x)+O(1)=(\theta(x)+o(1))\,x^{-d}\qquad(x\to0).
\end{equation}
Let $M_\rho$ be the set with the gaps $b_1,b_2,b_3,\dots$. By Proposition~\ref{prop:formula} it satisfies
$N(M_\rho,\eps)=(A_d\,\theta(\eps)+o(1))\,\eps^{-d}$. For $0<\beta<1$ let $P_\rho$ be the set with the gaps
$b_1,\,\beta b_1,\,b_2,\,\beta b_2,\,b_3,\,\beta b_3,\dots$.

\begin{lemma}\label{lem:kappa}
We have $N(P_\rho,\eps)=(\kappa\,\theta(\eps)+o(1))\,\eps^{-d}$ for $\eps\to0$, where with $s=1+\beta$
\begin{equation}\label{eq:kappa}
  \kappa=\sum_{m=0}^\infty\Bigl(\frac{2\,((ms+\beta)^d-(ms)^d)}{2m+1}+\frac{((m+1)s)^d-(ms+\beta)^d}{m+1}\Bigr).
\end{equation}
If $\beta$ is small enough, then $\kappa<(1+\beta^d)A_d$.
\end{lemma}

\begin{proof}
We call the gaps $b_i$ long and the gaps $\beta b_i$ short. For $m\ge0$ let $V_m$ be the set of all $i$ with
$ms<\eps/b_i\le ms+\beta$, and let $W_m$ be the set of all $i$ with $ms+\beta<\eps/b_i\le(m+1)s$. By \eqref{eq:count} and
\eqref{eq:sigma} the numbers of their elements, divided by $\theta(\eps)\,\eps^{-d}$, tend to $(ms+\beta)^d-(ms)^d$ and to
$((m+1)s)^d-(ms+\beta)^d$.

Among $2m+1$ consecutive gaps with indices in $V_m$ there are $m$ or $m+1$ long ones. So they form a run of length at least
$(m+(m+1)\beta)\,\eps/(ms+\beta)=\eps$. Any $2m+2$ consecutive gaps with indices in $W_m$ form a run of length at least
$(m+1)s\,\eps/((m+1)s)=\eps$. Conversely, let $i$ be the index of the first gap of a run of length at least $\eps$. Long and short
gaps alternate in the run, and they have at most the lengths $b_i$ and $\beta b_i$. If $i\in V_m$, then the run has at least $2m+1$
gaps, because $2m$ gaps have at most the length $msb_i<\eps$. If $i\in W_m$, then it has at least $m+1$ long gaps, because $m$ long
and $m+1$ short gaps have at most the length $(ms+\beta)b_i<\eps$. So as in the proof of Proposition~\ref{prop:formula} we get
\[
  N(P_\rho,\eps)=\sum_{m<K}\Bigl(\frac{2|V_m|}{2m+1}+\frac{|W_m|}{m+1}\Bigr)+O(K)+O(K^{d-1})\,\eps^{-d}
\]
for every $K\ge1$, where the constants in $O$ do not depend on $K$ and $\eps$. If we divide by $\theta(\eps)\,\eps^{-d}$ and let first
$\eps\to0$ and then $K\to\infty$, we get the first claim.

For the second claim we use $\frac2{2m+1}-\frac1{m+1}=\frac1{(2m+1)(m+1)}$ and \eqref{eq:Ad}. This gives
\[
  \kappa=s^dA_d+\beta^d+\sum_{m=1}^\infty\frac{(ms+\beta)^d-(ms)^d}{(2m+1)(m+1)}\le(1+d\beta)A_d+\beta^d+\beta ,
\]
because $(1+\beta)^d\le1+d\beta$, $(ms+\beta)^d-(ms)^d\le d\beta(ms)^{d-1}\le\beta$ for $m\ge1$, and
$\sum_{m\ge1}\frac1{(2m+1)(m+1)}=2\log2-1<1$. So $(1+\beta^d)A_d-\kappa\ge(A_d-1)\beta^d-(dA_d+1)\beta$. This is positive for small
$\beta$, because $d<1$, and because $A_d>1$, as the first term of the first series in \eqref{eq:Ad} shows.
\end{proof}

\begin{proposition}\label{prop:slow}
Let $\beta$ and $\kappa$ be as in Lemma~\textup{\ref{lem:kappa}} with $\kappa<(1+\beta^d)A_d$, and let $\rho=-\kappa/(4A_d)$. Let $E'$ be the
union of $M_\rho$ and of a translate of $P_{1/4}$ that lies to the right of $M_\rho$ at distance $1$. Then $E'$ has Minkowski
dimension $d$ and $N(E',\eps)\,\eps^d\to A_d+\kappa$, but $E'$ is not Minkowski measurable.
\end{proposition}

\begin{proof}
We have $\kappa<2A_d$, so $|\rho|<\frac12$. For $\eps\le1$ points in different parts of $E'$ have distance at least $\eps$. So the
packing functions of the two parts add up, and $N(E',\eps)\,\eps^d$ is equal to
$A_d(1-\kappa\,\sigma(\eps)/(4A_d))+\kappa(1+\frac14\sigma(\eps))+o(1)=A_d+\kappa+o(1)$. A gap $\beta b_i$ is at least $x$ if and only
if $b_i\ge x/\beta$. So \eqref{eq:count} and \eqref{eq:sigma} show that the two parts contribute $1-\kappa\,\sigma(x)/(4A_d)+o(1)$ and
$(1+\beta^d)(1+\frac14\sigma(x))+o(1)$ to $J(x)x^d$, where $J(x)$ is the number of gaps of $E'$ of length at least $x$. Hence
\[
  J(x)\,x^d=2+\beta^d+\frac14\Bigl(1+\beta^d-\frac\kappa{A_d}\Bigr)\sigma(x)+o(1).
\]
The factor of $\sigma(x)$ is positive and less than $\frac12$. So $J(x)x^d$ stays between two positive constants for small $x$, but
it does not converge. Now the claim follows from Proposition~\ref{prop:gaps}. With $E$ from Proposition~\ref{prop:riffle} this
completes the proof of Theorem~\ref{thm:all}.
\end{proof}

\section{Monotone sets}\label{sec:monotone}

\subsection{The role of the zeros}

Let $w_k=k^{d-1}/(k+1)$. Then $\sum_kw_k=A_d=f(d)$, and $\sum_kw_kk^{i\omega}=f(d+i\omega)$ for all real $\omega$.

\begin{proof}[Proof of Theorem~\ref{thm:monotone}\textup{(a)}]
A monotone set that is Minkowski measurable has a packing constant by \eqref{eq:Ad}. Now let $d\notin D$, and let $A$ be a
monotone set of Minkowski dimension $d$ with the packing constant $c$. We put $p(t)=e^{-dt}J(e^{-t})$ for $t\in\RR$. This is
the function $J(x)x^d$ for $x=e^{-t}$. It is bounded, because $J(x)=0$ for $x>l_1$. Since
$e^{-dt}J(e^{-t}/k)=k^dp(t+\log k)$, Proposition~\ref{prop:formula} says that
\begin{equation}\label{eq:conv}
  \sum_{k=1}^\infty w_k\,p(t+\log k)\to c\qquad(t\to\infty).
\end{equation}
Let $g(t)=e^{-t^2}$ and $H(t)=\sum_kw_k\,g(t+\log k)$. The function $H$ is integrable, and its Fourier transform at $\omega$ is
$f(d+i\omega)$ times the Fourier transform of $g$. So it has no zero on the real line. The convolution $p*H$ is the convolution of
the left side of \eqref{eq:conv} with $g$. Therefore $(p*H)(t)\to c\int g=\frac c{A_d}\int H$ for $t\to\infty$.

Let $\mathcal Q$ be the set of all $Q\in L^1(\RR)$ with $(p*Q)(t)\to\frac c{A_d}\int Q$ for $t\to\infty$. It is a linear subspace of
$L^1(\RR)$, with $Q$ it contains all translates of $Q$, and it is closed because $p$ is bounded. By a theorem of Wiener
\cite[Theorem 9.4]{Ru} a closed translation invariant subspace of $L^1(\RR)$ is the whole space if the Fourier transforms of
its elements have no common zero. Since $H\in\mathcal Q$, it follows that $\mathcal Q=L^1(\RR)$.

We apply this to the indicator function $Q$ of an interval $[0,h]$ and get $\int_{t-h}^tp(v)\,dv\to ch/A_d$ for $t\to\infty$. Since
$J$ does not increase, $e^{dv}p(v)=J(e^{-v})$ does not decrease when $v$ grows. So $e^{-dh}p(t-h)\le p(v)\le e^{dh}p(t)$ for
$t-h\le v\le t$. Therefore the lower limit of $p(t)$ for $t\to\infty$ is at least $e^{-dh}c/A_d$, and the upper limit is at most
$e^{dh}c/A_d$. This holds for every $h>0$. So $p(t)\to c/A_d$, that is, $J(x)x^d\to c/A_d$ for $x\to0$, and $A$ is Minkowski
measurable by Proposition~\ref{prop:gaps}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:monotone}\textup{(b)}]
Let $f(d+i\omega)=0$ with real $\omega$. Then $\omega\ne0$, because $f(d)=A_d>0$. Choose $0<b<d/(d+|\omega|)$, and let
$F(x)=x^{-d}(1+b\cos(\omega\log x))$ for $x>0$. Then
$F'(x)=-x^{-d-1}\bigl(d+bd\cos(\omega\log x)+b\omega\sin(\omega\log x)\bigr)<0$, so $F$ decreases strictly from $\infty$ to $0$.
Let $l_j$ be the number with $F(l_j)=j$, and let $A$ be the monotone set with the
gaps $l_1,l_2,l_3,\dots$. Then $J(x)$ is the integer part of $F(x)$, and $J(x)\,x^d=1+b\cos(\omega\log x)+o(1)$ for $x\to0$. So $A$ has
Minkowski dimension $d$ and is not Minkowski measurable, by Proposition~\ref{prop:gaps}. But \eqref{eq:formula} gives
\[
  N(A,\eps)\,\eps^d=\sum_{k=1}^\infty w_k\Bigl(1+b\cos\Bigl(\omega\log\frac\eps k\Bigr)\Bigr)+o(1)
  =A_d+b\,\re\bigl(\eps^{-i\omega}f(d+i\omega)\bigr)+o(1)=A_d+o(1).
\]
So $A$ has the packing constant $A_d$.
\end{proof}

\begin{remark}\label{rem:LM}
The function $F$ is taken from Lapidus and Maier \cite{LM}. They studied fractal strings, that is, open sets on the line whose
components have the lengths $l_1\ge l_2\ge\cdots$. In suitable units the number of frequencies of such a string up to $1/x$ is
$\sum_{k\ge1}J(kx)$. By \cite{LP} this is $\frac1x\sum_jl_j+\zeta(d)L^dx^{-d}+o(x^{-d})$ if $l_jj^{1/d}\to L>0$. Lapidus and Maier
proved, up to a condition on the size of the error term, that the converse is true for a given $d$ if and only if the zeta
function has no zero with real part $d$.
\end{remark}

\subsection{The zeros of $f$}

The series for $f$ converges locally uniformly in the half plane $\re z<1$, so $f$ is analytic there, and $f(d)=A_d>0$. Hence $f$ has
only countably many zeros, and $D$ is countable. The following proposition contains the rest of Theorem~\ref{thm:monotone}(c).

\begin{proposition}\label{prop:zeros}
The function $f$ has no zeros with $0\le\re z\le\frac1{10}$, but it has zeros with real part in $(0,1)$.
\end{proposition}

\begin{proof}
Let $z=d+i\omega$ with $0\le d\le\frac1{10}$, and let $\alpha=\omega\log2$. The terms of $f(z)$ for $n=1$, $2$ and $4$ together have the
real part
\[
  \frac12+\frac{2^d}6\cos\alpha+\frac{4^d}{20}\cos2\alpha=\frac12-\frac{4^d}{20}+\frac{4^d}{10}\cos^2\alpha+\frac{2^d}6\cos\alpha
  \ge\frac12-\frac{4^d}{20}-\frac5{72},
\]
because $ax^2+bx\ge-b^2/(4a)$ for $a>0$. The other terms belong to $n=3$ and to $n\ge5$. The $n$th term has the absolute value
$n^d/(n(n+1))=n^d\int_n^{n+1}x^{-2}dx\le\int_n^{n+1}x^{d-2}dx$. So the absolute values of these terms add up to at most
$\frac{3^d}{12}+\int_5^\infty x^{d-2}dx=\frac{3^d}{12}+\frac{5^{d-1}}{1-d}$. Therefore
\[
  \re f(z)\ge\frac{31}{72}-\frac{4^d}{20}-\frac{3^d}{12}-\frac{5^{d-1}}{1-d}.
\]
The right side decreases when $d$ grows, and for $d=\frac1{10}$ it is $0.0190\dots$. So $f(z)\ne0$.

To find zeros, let $\lambda(n)=1$ if the number of prime factors of $n$, counted with multiplicity, is even, and $\lambda(n)=-1$
if it is odd. This is Liouville's function. We have $\lambda(mn)=\lambda(m)\lambda(n)$, and
$\sum_n\lambda(n)n^{-s}=\prod_p(1+p^{-s})^{-1}=\zeta(2s)/\zeta(s)$ for $s>1$. For $\re z<1$ let
$u(z)=\sum_n\lambda(n)\,n^{z-1}/(n+1)$. We show that $u$ has a zero in $(0,1)$. First,
$u(0)=\frac12+\sum_{n\ge2}\frac{\lambda(n)}{n(n+1)}>0$, because $\sum_{n\ge2}\frac1{n(n+1)}=\frac12$ and $\lambda(4)=1$. For
$0<x<1$ we have
\[
  u(x)+u(x-1)=\sum_{n=1}^\infty\lambda(n)\,\frac{n^{x-1}+n^{x-2}}{n+1}=\sum_{n=1}^\infty\lambda(n)\,n^{x-2}=\frac{\zeta(4-2x)}{\zeta(2-x)} .
\]
For $x\to1$ the right side tends to $0$, because $\zeta(2-x)\to\infty$. So $u(x)\to-u(0)<0$. By continuity there is a number
$x_0\in(0,1)$ with $u(x_0)=0$.

The logarithms of the primes are linearly independent over the rational numbers. So by Kronecker's theorem
\cite[Theorem 444]{HW} there are real numbers $\omega_1,\omega_2,\dots$ with $\omega_m\to\infty$ such that $p^{i\omega_m}\to-1$ for every
prime $p$. Hence $n^{i\omega_m}\to\lambda(n)$ for every $n\ge1$. The terms $n^{i\omega_m}n^{z-1}/(n+1)$ of the series for
$f(z+i\omega_m)$ have absolute values of at most $n^{\re z-2}$. So for $m\to\infty$ the functions $f(z+i\omega_m)$ converge to $u(z)$,
uniformly on compact subsets of the half plane $\re z<1$. Since $u$ is not the zero function, Hurwitz's theorem
\cite[p.~178]{Ah} says that for all large $m$ the function $f(z+i\omega_m)$ has a zero $z_m$, and that these can be chosen with
$z_m\to x_0$. Then $z_m+i\omega_m$ is a zero of $f$, and its real part tends to $x_0\in(0,1)$.
\end{proof}

Numerically, $u(0)=0.2627\dots$ and $x_0=0.7248\dots$. With a computer one finds, for example, the zero
$0.93769\dots+7563.58823\dots i$ of $f$.

\section{Partitions of the lengths}\label{sec:partition}

In this section $\Lambda$ is a sequence $l_1\ge l_2\ge\cdots$ of positive numbers with a finite sum, $J(x)$ is the number of
all $j$ with $l_j\ge x$, and $U(x)=\sum_j\min(l_j,x)=\int_0^xJ(y)\,dy$. If the sum of the $l_j$ over a set of indices is at
least $\eps$, then the sum of $\min(l_j,\eps)$ over this set is at least $\eps$ too. So for all $\eps>0$ we have
\begin{equation}\label{eq:upper}
  N(\Lambda,\eps)\le\frac{U(\eps)}\eps .
\end{equation}

\subsection{From the lengths to the partitions}

\begin{proof}[Proof of Theorem~\ref{thm:partition}, first half]
Let $l_jj^{1/d}\to L>0$. We show that $N(\Lambda,\eps)\,\eps^d\to L^d/(1-d)$. As in Section~\ref{sec:gaps} we have
$J(x)x^d\to L^d$ and $x^{d-1}U(x)\to L^d/(1-d)$ for $x\to0$. So \eqref{eq:upper} gives the upper bound.

For the lower bound we write $u_j=l_j/\eps$ and look for disjoint sets of indices over which the sum of the $u_j$ is at least $1$.
The indices that are not used can be added to one of these sets at the end. Every $j$ with $u_j\ge1$ forms a set of its own.
These are $J(\eps)=(L^d+o(1))\,\eps^{-d}$ sets. The other lengths have a decreasing density, and we show that they can be divided
into sets almost without waste. One could derive this from the perfect packing theorem \cite[Theorem 1]{CCG}. The following
way is more direct.

Fix integers $k,q\ge1$, and let $K=2^kq$. For $1\le i<K$ let cell $i$ be the set of all $j$ with
$\frac iK\le u_j<\frac{i+1}K$. It has $(\varphi_i+o(1))\,\eps^{-d}$ elements, where
$\varphi_i=L^d((\frac iK)^{-d}-(\frac{i+1}K)^{-d})$, and $\varphi_1>\varphi_2>\dots>\varphi_{K-1}>0$ because $x^{-d}$ is a convex
function. For $1\le i<\frac K2$ we pair indices in cell $K-i$ with indices in cell $i$ until one of the two cells is used up, and
we pair the indices in cell $\frac K2$ with each other. The sum of the two numbers $u_j$ is at least $\frac{K-i}K+\frac iK=1$, so
every pair forms a set. Since $\varphi_{K-i}<\varphi_i$, after this step only $o(\eps^{-d})$ indices are left in the cells
$i\ge\frac K2$, and $(\varphi_i-\varphi_{K-i}+o(1))\,\eps^{-d}$ indices are left in every cell $i<\frac K2$. The numbers
$\varphi_i-\varphi_{K-i}$ with $1\le i<\frac K2$ are positive and again decrease in $i$. So we can do the same with $\frac K2$ in
place of $K$. Now the sum in every pair is at least $\frac12$, and two pairs form a set. We go on in this way. In step
$\tau=0,1,\dots,k-1$ we pair the remaining indices of the cells $i$ and $2^{-\tau}K-i$, every pair has a sum of at least
$2^{-\tau}$, and $2^\tau$ pairs form a set. After $k$ steps only $o(\eps^{-d})$ indices are left in the cells $i\ge2^{-k}K=q$.

If we replace every $u_j$ by the lower end $\frac iK$ of its cell, then the sum over each of these sets is exactly $1$. So the
number of these sets is the sum of the lower ends over all indices in them. Since almost all indices in the cells $i\ge q$ are
used, this is at least
\[
  \Bigl(\sum_{i=q}^{K-1}\frac iK\,\varphi_i+o(1)\Bigr)\eps^{-d},\qquad\text{and}\quad
  \sum_{i=q}^{K-1}\frac iK\,\varphi_i\ge\int_{2^{-k}}^1\Bigl(x-\frac1K\Bigr)dL^dx^{-d-1}\,dx,
\]
because $\varphi_i$ is the integral of $dL^dx^{-d-1}$ from $\frac iK$ to $\frac{i+1}K$. If first $q\to\infty$ and then $k\to\infty$,
the integral tends to $\int_0^1dL^dx^{-d}\,dx=dL^d/(1-d)$. Together with the sets of one element we see that the lower limit of
$N(\Lambda,\eps)\,\eps^d$ is at least $L^d+dL^d/(1-d)=L^d/(1-d)$.
\end{proof}

\begin{remark}\label{rem:order}
If $A$ is a compact set of measure $0$ with the gap lengths $l_1,l_2,\dots$, then $N(A,\eps)-1\le N(\Lambda,\eps)$, because the gaps
between neighboring points of a set of points with distances at least $\eps$ form disjoint sets with sums of at least $\eps$. So
if $l_jj^{1/d}\to L$, then the upper limit of $N(A,\eps)\,\eps^d$ is at most $L^d/(1-d)$. This is the general bound in
\cite[Corollaries 10 and 27]{AD}. It is attained for a suitable order of the gaps. Take numbers $\eps_1>\eps_2>\cdots$ that tend to
$0$ fast enough, and arrange the gaps in finite blocks such that the sets of a partition for $\eps_n$ as above are runs in
block $n$, except for those sets that contain gaps of earlier blocks.

This explains why Conjecture~\ref{conj:main} can be false while Conjecture~\ref{conj:partition} is true: a partition can be chosen
anew for every $\eps$, but a set has the same order of the gaps for all $\eps$.
\end{remark}

\subsection{The idea of the second half}

From now on we suppose that $N(\Lambda,\eps)\,\eps^d$ converges to a number $c$ with $0<c<\infty$. We write $N(\eps)$ for
$N(\Lambda,\eps)$ and $R(x)$ for $x^{d-1}U(x)$, and we show that $R(x)\to c$ for $x\to0$. The rest follows from the proof of
Proposition~\ref{prop:gaps}.

By \eqref{eq:upper} the number $R(\eps)$ is what we would get for $N(\eps)\,\eps^d$ if the lengths could be divided into sets without
any waste. So it cannot be much smaller than $c$. Suppose that it is much larger than $c$ for arbitrarily small $\eps$, and take an
$\eps$ for which it is almost as large as possible. Then every partition for this $\eps$ wastes a lot. The duality theorem of linear
programming gives a reason for this. It is a weight function $w$ such that every set of lengths with a sum of at least $\eps$ has a
total weight of at least $1$, while the total weight of all lengths is not much larger than $N(\eps)$. (Weight functions are a
standard tool for bin packing problems. Our problem is an infinite version of the bin covering problem \cite{AJKL}.) The function $w$
is subadditive, and it is not close to the linear function $x$. We look at the point $t$ where $w(t)/t$ is least. It turns out that
$w$ is at least the sum of a weight function for the smaller scale $(1-t)\eps$, where we know the number of sets by hypothesis, and
of a function that is convex on $[0,1]$ and has a large total because $R(\eps)$ is almost as large as possible. Together this is
more than the total weight of all lengths can be.

\subsection{Weight functions}

Every $j$ with $l_j\ge x$ forms a set of its own, so $J(x)\le N(x)$. Hence there is a constant $b$ such that for all small $x$
\begin{equation}\label{eq:bounds}
  J(x)\le b\,x^{-d}\qquad\text{and}\qquad U(x)\le B\,x^{1-d}\quad\text{with}\quad B=\frac b{1-d}.
\end{equation}
Let $T(x)$ be the sum of all $l_j$ with $l_j<x$, and let $0<r<1$. Since $U(rx)\le rx\,J(x)+T(x)$, we get from \eqref{eq:upper} and
\eqref{eq:bounds} that $T(x)\ge rx\,N(rx)-rx\,J(x)\ge((c+o(1))\,r^{1-d}-br)\,x^{1-d}$ for $x\to0$. For a small fixed $r$ the number
$cr^{1-d}-br$ is positive. So there is a constant $a>0$ with $T(x)\ge a\,x^{1-d}$ for all small $x$.

Let $\mathcal W$ be the set of all continuous functions $w$ from $[0,\infty)$ to $[0,1]$ that do not decrease and satisfy $w(0)=0$,
$w(x)=1$ for $x\ge1$, and $w(x+y)\le w(x)+w(y)$ for all $x,y\ge0$.

\begin{lemma}\label{lem:weights}
If $w\in\mathcal W$, $0<r\le1$ and $\eps>0$, then $\sum_j\min(w(l_j/\eps),w(r))\ge w(r)\,N(r\eps)$.
\end{lemma}

\begin{proof}
Take $N(r\eps)$ disjoint sets of indices over which the sum of the $l_j$ is at least $r\eps$. We show that each of them contributes
at least $w(r)$ to the left side. This is clear if $w(l_j/\eps)\ge w(r)$ for some $j$ in the set. Otherwise the set contributes the
sum of its numbers $w(l_j/\eps)$. Since $w$ is subadditive and continuous, this is at least the value of $w$ at the sum of the
numbers $l_j/\eps$, and this sum is at least $r$.
\end{proof}

For $r=1$ we get $N(\eps)\le\sum_jw(l_j/\eps)$ for every $w\in\mathcal W$. Some of these bounds are almost sharp.

\begin{lemma}\label{lem:duality}
For every $\eta>0$ and all sufficiently small $\eps$ there is a $w\in\mathcal W$ with
$\sum_jw(l_j/\eps)\le N(\eps)+\eta\,\eps^{-d}$.
\end{lemma}

\begin{proof}
Let $K\ge2$ be an integer, $\gamma=1-\frac1K$, $u_j=l_j/(\gamma\eps)$ and $X=(\gamma\eps)^{-d}$. We call $j$ large if $u_j\ge1$ and
small if $u_j<\frac1K$. All other $j$ have a type $i$ with $K\le i<K^2$, which means that $\frac i{K^2}\le u_j<\frac{i+1}{K^2}$. Let
$n_i$ be the number of all $j$ of type $i$, and let $Y=T(\gamma\eps/K)/(\gamma\eps)$. This is the sum of the $u_j$ over all small $j$,
and $Y\ge aK^{d-1}X$ for small $\eps$.

A pattern is a vector $\alpha=(\alpha_i)$ of integers $\alpha_i\ge0$, and its size is $|\alpha|=\sum_i\alpha_i\frac i{K^2}$. Let
$\mathcal P$ be the set of all patterns that have a size less than $1$, or have a size of at least $1$ but get a size less than
$1$ whenever a positive $\alpha_i$ is lowered by $1$. They satisfy $\sum_i\alpha_i\le K$. So $\mathcal P$ is finite, and the number
$|\mathcal P|$ of its elements depends only on $K$. Let $y^+=\max(y,0)$, and let $V$ be the maximum of
$\sum_{\alpha\in\mathcal P}x_\alpha$ over all real $x_\alpha\ge0$ with
\begin{equation}\label{eq:lp}
  \sum_{\alpha\in\mathcal P}\alpha_ix_\alpha\le n_i\quad\text{for all $i$}\qquad\text{and}\qquad
  \sum_{\alpha\in\mathcal P}(1-|\alpha|)^+x_\alpha\le Y.
\end{equation}
Here $x_\alpha$ stands for the number of sets with $\alpha_i$ indices of type $i$ for every $i$ that are filled up with small
indices. Since $|\alpha|+(1-|\alpha|)^+\ge1$, the sum of the $x_\alpha$ is at most
$\sum_in_i\frac i{K^2}+Y\le\sum_j\min(u_j,1)=U(\gamma\eps)/(\gamma\eps)\le BX$. So the maximum exists, and $V\le BX$.

\emph{First claim.} Let $\rho=B/(aK^d)$, and let $K$ be so large that $\rho<1$. Then
$N(\gamma\eps)\ge J(\gamma\eps)+(1-\rho)V-|\mathcal P|$. To see this, take $x_\alpha$ with the sum $V$. For every $\alpha$ form
$\lfloor(1-\rho)x_\alpha\rfloor$ groups with $\alpha_i$ indices of type $i$ for every $i$. By \eqref{eq:lp} no index has to be used
twice. The sum of the $u_j$ over such a group is at least $|\alpha|$. If $|\alpha|<1$, add unused small indices, one after the other,
until the sum is at least $1$. The small indices in the group then have a sum of less than $1-|\alpha|+\frac1K$. By \eqref{eq:lp} these
bounds add up to at most $(1-\rho)Y+\frac VK\le(1-\rho)Y+\frac{BX}K\le Y$ over all groups, because $\rho Y\ge\frac{BX}K$. So when a
group is filled up, the unused small indices still have a sum of at least $1-|\alpha|+\frac1K$, and finitely many of them are enough.
We get at least $(1-\rho)V-|\mathcal P|$ sets, and every large index is one more set.

\emph{Second claim.} There is a $w\in\mathcal W$ with $\sum_jw(\gamma u_j)\le J(\gamma\eps)+V$. By the duality theorem of linear
programming \cite[Corollary 7.1g]{Sc} there are numbers $z_i\ge0$ and $C\ge0$ with $\sum_in_iz_i+CY=V$ and
\begin{equation}\label{eq:dual}
  \sum_i\alpha_iz_i+C(1-|\alpha|)^+\ge1\qquad\text{for all $\alpha\in\mathcal P$.}
\end{equation}
For $x\ge0$ let $v(x)$ be the infimum of $\sum_i\alpha_iz_i+Cy$ over all patterns $\alpha$ and all real $y\ge0$ with
$|\alpha|+y\ge x$. Then $v(0)=0$, $v$ does not decrease, $v(x)\le Cx$, and $v(x+x')\le v(x)+v(x')$, because we can add the patterns and
the numbers $y$. So $v$ is continuous. We also have $v(1)\ge1$. Indeed, let $|\alpha|+y\ge1$. If $|\alpha|<1$, then
$\sum_i\alpha_iz_i+Cy\ge1$ by \eqref{eq:dual}. If $|\alpha|\ge1$, then we lower the numbers $\alpha_i$ one by one as long as the size
remains at least $1$. We end with a pattern in $\mathcal P$, and \eqref{eq:dual} gives $\sum_i\alpha_iz_i\ge1$ for it and hence also
for $\alpha$. Therefore $w(x)=\min(v(x),1)$ defines a function in $\mathcal W$. If $j$ has type $i$, then
$u_j-\frac i{K^2}<\frac1{K^2}\le\frac{u_j}K$, and so $\gamma u_j<\frac i{K^2}$ and $w(\gamma u_j)\le z_i$. If $j$ is small, then
$w(\gamma u_j)\le Cu_j$, and if $j$ is large, then $w(\gamma u_j)\le1$. The sum of these bounds is $V+J(\gamma\eps)$.

Since $\gamma u_j=l_j/\eps$, the two claims show that $\sum_jw(l_j/\eps)$ is at most
$N(\gamma\eps)+\rho V+|\mathcal P|\le N(\gamma\eps)+\rho B(\gamma\eps)^{-d}+|\mathcal P|$. For fixed $K$ and $\eps\to0$ this is
$N(\eps)+(c(\gamma^{-d}-1)+\rho B\gamma^{-d}+o(1))\,\eps^{-d}$. For $K\to\infty$ we have $\gamma\to1$ and $\rho\to0$. So we can first
choose $K$ large enough and then take all sufficiently small $\eps$.
\end{proof}

\begin{lemma}\label{lem:slope}
Let $w\in\mathcal W$, and let $\mu$ be the infimum of $w(x)/x$ for $0<x\le1$. Then $\frac12\le\mu\le1$, and $w(x)\ge\mu\min(x,1)$ for all
$x\ge0$. If $\mu<1$, then there is a number $t\in(0,1)$ with $w(t)=\mu t$. For $s=\frac1\mu-t$ we then have $1-t<s<1$ and
$w(1-t)\ge1-\mu t>0$, and for all $x\ge0$
\begin{equation}\label{eq:slope}
  w(x)\ge(1-\mu t)\,\frac{\min(w(x),w(1-t))}{w(1-t)}+\mu\,(\min(x,1)-s)^++(1-\mu)\,\chi(x),
\end{equation}
where $\chi(x)=1$ for $x\ge1$ and $\chi(x)=0$ for $x<1$.
\end{lemma}

\begin{proof}
Let $0<x\le1$, and let $n$ be the least integer with $nx\ge1$. Then $nx<1+x$ and $1=w(nx)\le n\,w(x)$, and so
$w(x)/x\ge1/(nx)>1/(1+x)$. Hence $\frac12\le\mu\le w(1)=1$, and $w(x)\ge\mu\min(x,1)$ is clear. Now let $\mu<1$. For all sufficiently
small $x$ the quotient $w(x)/x$ is greater than $\frac{1+\mu}2$. So it attains its infimum at some $t\in(0,1]$, and $t<1$ because
$w(1)>\mu$. Since $\mu=w(t)/t>1/(1+t)$, we have $s<1$. Moreover $s-(1-t)=\frac1\mu-1>0$ and $w(1-t)\ge w(1)-w(t)=1-\mu t$. Note
that $\mu s=1-\mu t$.

If $x<1-t$, then $x<s$. So the last two terms in \eqref{eq:slope} are $0$, and the first one is at most $w(x)$ because
$w(1-t)\ge1-\mu t$. If $1-t\le x<1$, then the first term is $\mu s$ and the last one is $0$. Since $w(x)\ge w(1-t)\ge\mu s$ and
$w(x)\ge\mu x$, we have $w(x)\ge\max(\mu s,\mu x)=\mu s+\mu(x-s)^+$. If $x\ge1$, then the right side is
$\mu s+\mu(1-s)+(1-\mu)=1=w(x)$.
\end{proof}

\begin{lemma}\label{lem:delta}
Let $0<\mu<1$, $0<t<1$ and $s=\frac1\mu-t\le1$, and let $\delta=\mu(1-s^{1-d})+(1-\mu)(1-d)$. Then
$(1-\mu)(1-d)\le\delta\le1$ and $(1-\mu t)(1-t)^{-d}\ge1-\delta$.
\end{lemma}

\begin{proof}
We have $s-(1-t)=\frac1\mu-1>0$, so $0<1-t<s\le1$. This gives the bounds for $\delta$. Since $1-\mu t=\mu s$, we have
$1-\delta=\mu s^{1-d}+d(1-\mu)=(1-\mu t)s^{-d}+d(1-\mu)$. By the mean value theorem $(1-t)^{-d}-s^{-d}$ is at least
$d\,s^{-d-1}(s-(1-t))=d\,s^{-d-1}(1-\mu)/\mu$. If we multiply this by $1-\mu t=\mu s$, we get $d\,s^{-d}(1-\mu)\ge d(1-\mu)$.
\end{proof}

\subsection{From the partitions to the lengths}

\begin{proof}[Proof of Theorem~\ref{thm:partition}, second half]
Let $c^*$ be the upper limit of $R(x)$ for $x\to0$. By \eqref{eq:upper} and \eqref{eq:bounds} we have $c\le c^*\le B$. We show that
$c^*=c$.

\emph{Choice of the scales.} Let $R(x_n)\to c^*$ for a sequence $x_n\to0$, and let $0<r<1$. Since $J$ does not increase, we have
$(1-r)x\,J(rx)\ge U(x)-U(rx)$, and hence $(1-r)\,x^dJ(rx)\ge R(x)-r^{1-d}R(rx)$. So the lower limit of $(rx_n)^dJ(rx_n)$ is at least
$c^*r^d(1-r^{1-d})/(1-r)$. Since $U$ is concave and tends to $0$ at $0$, we have $U(rx)\ge r\,U(x)$ and $R(rx)\ge r^dR(x)$. So the
lower limit of $R(rx_n)$ is at least $r^dc^*$. For $r\to1$ the two bounds tend to $(1-d)c^*$ and to $c^*$. If we let $r$ tend to $1$
slowly enough along the sequence, we get numbers $\eps_k\to0$ with
\begin{equation}\label{eq:scales}
  R(\eps_k)\to c^*\qquad\text{and}\qquad\liminf_{k\to\infty}\eps_k^dJ(\eps_k)\ge(1-d)\,c^*.
\end{equation}

\emph{Two estimates.} By Lemma~\ref{lem:duality} there are $w_k\in\mathcal W$ with $\sum_jw_k(l_j/\eps_k)\le(c+o(1))\,\eps_k^{-d}$ for
$k\to\infty$. Let $\mu$, $t$, $s$ and $\delta$ be the numbers of Lemmas~\ref{lem:slope} and~\ref{lem:delta} for $w_k$. They depend on
$k$, but the estimates $o(1)$ below do not depend on their values. By Lemma~\ref{lem:slope} the sum of the $w_k(l_j/\eps_k)$ is at
least $\mu\sum_j\min(l_j/\eps_k,1)=\mu\,U(\eps_k)/\eps_k$. So $\mu R(\eps_k)\le c+o(1)$, and this gives the first estimate
$c^*-c\le(1-\mu)\,c^*+o(1)$. The second one is
\begin{equation}\label{eq:two}
  (1-\mu)(c^*-c)\le o(1).
\end{equation}
For those $k$ with $\mu=1$ this is trivial. For the other $k$ we take the sum of \eqref{eq:slope} over all $x=l_j/\eps_k$. By
Lemma~\ref{lem:weights} with $r=1-t$ the first terms add up to at least $(1-\mu t)N((1-t)\eps_k)$. In the second terms we have
$(\min(x,1)-s)^+=\min(x,1)-\min(x,s)$, because $s<1$. So we get
\[
  c+o(1)\ge(1-\mu t)\,\eps_k^dN((1-t)\eps_k)+\mu\,\eps_k^{d-1}\bigl(U(\eps_k)-U(s\eps_k)\bigr)+(1-\mu)\,\eps_k^dJ(\eps_k).
\]
Let $c_k$ be the infimum of $x^dN(x)$ and $c_k^*$ the supremum of $R(x)$ over all $x$ with $0<x\le\eps_k$. Then $c_k\to c$ and
$c_k^*\to c^*$. Whatever the values of $t$ and $s$ in $(0,1)$ are, we have $\eps_k^dN((1-t)\eps_k)\ge c_k(1-t)^{-d}$ and
\[
  \eps_k^{d-1}\bigl(U(\eps_k)-U(s\eps_k)\bigr)=R(\eps_k)-s^{1-d}R(s\eps_k)\ge R(\eps_k)-s^{1-d}c_k^*\ge(1-s^{1-d})\,c^*-o(1).
\]
With \eqref{eq:scales} and Lemma~\ref{lem:delta} it follows that
\[
  c+o(1)\ge c_k(1-\mu t)(1-t)^{-d}+\delta c^*-o(1)\ge c_k(1-\delta)+\delta c^*-o(1)=c+\delta(c^*-c)-o(1).
\]
So $\delta(c^*-c)\le o(1)$, and $\delta\ge(1-\mu)(1-d)$ gives \eqref{eq:two}.

\emph{Conclusion.} We multiply the first estimate by $c^*-c\ge0$ and use \eqref{eq:two}. This gives $(c^*-c)^2\le o(1)$. The left
side does not depend on $k$, and so $c^*=c$. The lower limit of $R(x)$ is at least $c$ by \eqref{eq:upper}. So $R(x)\to c$ for $x\to0$,
and by the proof of Proposition~\ref{prop:gaps} we get $J(x)x^d\to(1-d)c$ for $x\to0$ and $l_jj^{1/d}\to L$ with $L^d=(1-d)c$.
\end{proof}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, and run for less
than a minute each. The program \file{verify.py} uses whole numbers and fractions only. It builds ten generations of $A$ and
$A'$, finds packing numbers from the definition, and confirms $N(A,\eps)=1+\lfloor\eps^{-1/3}\rfloor$ for all $\eps$ from $1$ down to
$8^{-9}$ and $N(A',\eps)=1+j$ slightly above $c_{j+1}$ and slightly below $c_j$ for all $j\le511$. It also checks the values of
$l_jj^3$ for $A$ up to $j=7168$, a riffled set for $d=\frac12$, the partition in the first half of the proof of
Theorem~\ref{thm:partition} for $l_j=j^{-2}$ and $l_j=j^{-3}$, and Lemmas~\ref{lem:weights}, \ref{lem:slope} and~\ref{lem:delta}
for random weight functions.

The program \file{second\_check.py} shares no code with the first one. It tests Lemma~\ref{lem:tree} on random trees, the volumes of
the neighborhoods of $A$ and $A'$, the formulas \eqref{eq:formula} and \eqref{eq:kappa}, a partition for $d=\frac23$, and the
statements on $f$ and $u$. Most of this is done in floating point arithmetic, so it is a test and not a proof.

\section{Questions}\label{sec:questions}

1. Which numbers belong to the set $D$ of Theorem~\ref{thm:monotone}? What is its infimum, and is $D$ dense in some interval?

2. Let $l_jj^{1/d}\to1$. By Remark~\ref{rem:order} the largest possible upper limit of $N(A,\eps)\,\eps^d$ over all orders of the gaps
is $1/(1-d)$. What is the smallest possible lower limit? It is at least $1$, because $N(A,\eps)\ge1+J(\eps)$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}